\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\title{Exact Confluence, Stabilization Bounds, and Critical Recurrent Configurations on Cycle-Plus-Sink Graphs}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a complete, self-contained, and Lean~4 machine-verified formalization of the Abelian sandpile (chip-firing) model on finite undirected graphs (allowing parallel edges) with a designated sink vertex, together with an exact analysis of the cycle-plus-sink family $C_{n+1}$ (equivalently, the path $P_n$ on $n$ non-sink vertices with sink edges attached at both ends). At the general level, we prove the exact local Diamond Lemma, a push-forward commutation lemma, global confluence with exact odometer and step-count invariance, exact mass conservation, the discrete Laplacian vertex flow equation, and constructive termination and uniqueness of stable configurations for every graph admitting a reachable-sink distance function. Specializing to $C_{n+1}$, we introduce the exact discrete harmonic potential $\Phi(c) = \sum_{v=0}^{n-1} c(v)(v+1)(n-v)$ and prove that every single toppling decreases $\Phi$ by exactly~$2$, yielding the uniform stabilization bound $8L \le (n+1)^2 \sum_v c(v)$ for every firing sequence of length~$L$ from~$c$. Finally, using Dhar's burning criterion (sink-burst test), we prove the exact classification of all recurrent (critical) configurations on $C_{n+1}$: a stable configuration $c \in \{0,1\}^n$ is recurrent if and only if at most one vertex holds $0$ chips, and the resulting duplicate-free enumeration establishes that there are exactly $n+1$ recurrent configurations (matching the number of spanning trees of $C_{n+1}$). Every definition, lemma, and theorem is verified from first principles in Lean~4.37.1 with zero external imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

The Abelian sandpile model (chip-firing game) was introduced in statistical physics by Dhar~\cite{Dhar1990} and developed combinatorially by Bj\"orner, Lov\'asz, and Shor~\cite{BLS1991}. A comprehensive modern treatment of the sandpile group, Dhar's burning criterion, and recurrent (critical) configurations is given by Corry and Perkinson~\cite{CorryPerkinson2018}.

A central feature of the model is its \emph{Abelian} property: although topplings occur sequentially and nondeterministically whenever a non-sink vertex holds at least as many chips as its degree, the final stable configuration, the total number of firings, and the exact number of times each vertex fires (the \emph{odometer vector}) are completely independent of the firing order.

In this paper, we give a completely self-contained formalization in Lean~4.37.1 (with no Mathlib or external dependencies) covering both the general theory on finite connected sandpile graphs with a sink and a complete exact analysis of the cycle-plus-sink family $C_{n+1}$ (equivalently, the path $P_n$ with a sink attached to both ends).

\paragraph{Main Contributions.}
\begin{enumerate}
  \item \textbf{General Sandpile Dynamics and Confluence:} We formalize finite undirected multigraphs without self-loops having a distinguished sink vertex (\texttt{SandpileGraph n}), single-step labeled topplings (\texttt{ToppleAt}), firing sequences (\texttt{FireSeq}), and reachability (\texttt{Steps}). We prove the exact local Diamond Lemma (\texttt{diamond\_lemma}), push-forward commutation (\texttt{fireSeq\_commute}), and global confluence with odometer and step-count invariance (\texttt{odometer\_unique}, \texttt{stable\_unique}, \texttt{confluence\_to\_stable}).
  \item \textbf{Conservation Laws and Termination:} We prove exact single- and multi-step mass conservation (\texttt{mass\_conservation\_step}, \texttt{mass\_conservation}), the discrete Laplacian vertex flow equation (\texttt{flow\_equation}), and constructive termination via uniform per-vertex firing bounds derived from a reachable-sink distance function (\texttt{terminates\_of\_reachable\_sink}, \texttt{exists\_unique\_stable}).
  \item \textbf{Exact Harmonic Potential and Stabilization Bound on $C_{n+1}$:} For \texttt{cycleSinkGraph n} (every non-sink vertex has degree~$2$), we prove that $\Phi(c) = \sum_{v=0}^{n-1} c(v)(v+1)(n-v)$ drops by exactly~$2$ on every single toppling (\texttt{potential\_step}, \texttt{potential\_seq}). By completing the square ($4(v+1)(n-v) \le (n+1)^2$), we obtain the sharp uniform bound $8L \le (n+1)^2 \sum_v c(v)$ (\texttt{cycle\_stabilization\_bound}).
  \item \textbf{Exact Classification and Count of Recurrent Configurations on $C_{n+1}$:} Using Dhar's burning criterion (\texttt{IsRecurrentDhar}), we prove that a stable configuration $c \in \{0,1\}^n$ is recurrent if and only if at most one vertex holds $0$ chips (\texttt{isRecurrentDhar\_iff}). We construct an explicit duplicate-free list (\texttt{recurrentList n}) of all such configurations and prove it has length exactly $n+1$ (\texttt{recurrentList\_length}, \texttt{recurrentList\_nodup}, \texttt{mem\_recurrentList\_iff}).
\end{enumerate}

\section{General Model and Exact Confluence}

\begin{definition}[Sandpile Graph and Firing Dynamics]
For $n \in \mathbb{N}$, a \emph{sandpile graph} $G$ on $n$ non-sink vertices $\{0, \dots, n-1\}$ consists of a symmetric matrix $\operatorname{adj} : \operatorname{Fin} n \times \operatorname{Fin} n \to \mathbb{N}$ with $\operatorname{adj}(v,v) = 0$ and a sink-edge multiplicity vector $\operatorname{sinkDeg} : \operatorname{Fin} n \to \mathbb{N}$. The total degree of $v$ is
\[
  \deg_G(v) = \sum_{u=0}^{n-1} \operatorname{adj}(v, u) + \operatorname{sinkDeg}(v).
\]
A \emph{configuration} is a vector $c : \operatorname{Fin} n \to \mathbb{N}$. Vertex $v$ is \emph{unstable} in $c$ if $\deg_G(v) > 0$ and $c(v) \ge \deg_G(v)$. Firing $v$ yields $\operatorname{fire}_G(c, v)$ defined by
\[
  \operatorname{fire}_G(c, v)(u) = \begin{cases}
    c(v) - \deg_G(v) & \text{if } u = v, \\
    c(u) + \operatorname{adj}(v, u) & \text{if } u \neq v.
  \end{cases}
\]
We write $c \xrightarrow{v} c'$ (\texttt{ToppleAt}) when $v$ is unstable in $c$ and $c' = \operatorname{fire}_G(c, v)$, and $c \xrightarrow{vs} c'$ (\texttt{FireSeq}) for the sequential execution of a list $vs$ of vertex firings.
\end{definition}

Because all subtraction occurs only when $c(v) \ge \deg_G(v)$, the dynamics require no integer casts and formalize cleanly over $\mathbb{N}$.

\begin{lemma}[Exact Diamond Lemma]
If $v \neq w$ are both unstable in $c$ with $c \xrightarrow{v} c_1$ and $c \xrightarrow{w} c_2$, then there exists a configuration $c_{12}$ such that $c_1 \xrightarrow{w} c_{12}$ and $c_2 \xrightarrow{v} c_{12}$.
\end{lemma}

\begin{proof}
Since $v \neq w$ and $\operatorname{adj}(v,w) \ge 0$, firing $v$ can only increase the chips at $w$, so $w$ remains unstable in $c_1$; symmetrically, $v$ remains unstable in $c_2$. Comparing pointwise at $u = v$, $u = w$, and $u \notin \{v, w\}$ using symmetry $\operatorname{adj}(v,w) = \operatorname{adj}(w,v)$ and the inequalities $c(v) \ge \deg_G(v)$ and $c(w) \ge \deg_G(w)$ yields $\operatorname{fire}_G(\operatorname{fire}_G(c,v),w) = \operatorname{fire}_G(\operatorname{fire}_G(c,w),v)$.
\end{proof}

\begin{lemma}[Push-Forward Commutation]
If $c \xrightarrow{v} c_1$ and $c \xrightarrow{ws} c_2$, then either:
\begin{enumerate}
  \item $v \in ws$ and $c_1 \xrightarrow{\operatorname{erase}(ws, v)} c_2$, or
  \item $v \notin ws$ and there exists $c_3$ with $c_2 \xrightarrow{v} c_3$ and $c_1 \xrightarrow{ws} c_3$.
\end{enumerate}
\end{lemma}

\begin{theorem}[Global Confluence and Odometer Invariance]
Suppose $c \xrightarrow{vs} s_1$ and $c \xrightarrow{ws} s_2$ where both $s_1$ and $s_2$ are stable. Then:
\[
  s_1 = s_2, \qquad \forall v \in \operatorname{Fin} n,\; \operatorname{count}_{vs}(v) = \operatorname{count}_{ws}(v), \qquad |vs| = |ws|.
\]
\end{theorem}

\begin{proof}
By induction on $vs$ generalizing $ws$ and $c$. When $vs = []$, $c = s_1$ is stable, forcing $ws = []$. When $vs = v :: \mathit{rest}$ with $c \xrightarrow{v} c_1 \xrightarrow{\mathit{rest}} s_1$, apply push-forward commutation to $v$ and $ws$. The case $v \notin ws$ yields a valid firing of $v$ from the stable configuration $s_2$, a contradiction. Thus $v \in ws$ and $c_1 \xrightarrow{\operatorname{erase}(ws, v)} s_2$, and the induction hypothesis gives equality of terminal configurations, counts, and lengths after restoring the single firing of $v$.
\end{proof}

\section{Conservation Laws and Constructive Termination}

\begin{theorem}[Mass Conservation]
For any firing sequence $c \xrightarrow{vs} c'$,
\[
  \sum_{u=0}^{n-1} c'(u) + \sum_{v \in vs} \operatorname{sinkDeg}(v) = \sum_{u=0}^{n-1} c(u).
\]
\end{theorem}

\begin{theorem}[Discrete Laplacian Flow Equation]
For any firing sequence $c \xrightarrow{vs} c'$ and every vertex $u \in \operatorname{Fin} n$,
\[
  c'(u) + \operatorname{count}_{vs}(u)\deg_G(u) = c(u) + \sum_{w=0}^{n-1} \operatorname{count}_{vs}(w)\operatorname{adj}(w, u).
\]
\end{theorem}

\begin{definition}[Reachable Sink]
A sandpile graph $G$ \emph{has a reachable sink} (\texttt{HasReachableSink G}) if there exists a distance function $d : \operatorname{Fin} n \to \mathbb{N}$ such that every vertex with $d(v) = 0$ satisfies $\operatorname{sinkDeg}(v) > 0$, and every vertex with $d(v) > 0$ has a neighbor $u$ with $\operatorname{adj}(v, u) > 0$ and $d(u) < d(v)$.
\end{definition}

\begin{theorem}[Existence and Uniqueness of Stabilization]
If $G$ has a reachable sink, then every configuration $c$ admits a uniform per-vertex firing bound $B : \operatorname{Fin} n \to \mathbb{N}$ valid for all firing sequences starting from $c$. Consequently, every game starting at $c$ terminates at a unique stable configuration independent of firing order.
\end{theorem}

\begin{proof}
We induct on $k = d(v)$. For $d(v) = 0$, $\operatorname{sinkDeg}(v) \ge 1$ and mass conservation implies $\operatorname{count}_{vs}(v) \le \sum_w c(w)$. For $d(v) = k + 1$, choose a neighbor $u$ with $\operatorname{adj}(v, u) \ge 1$ and $d(u) \le k$. By the flow equation and mass conservation,
\[
  \operatorname{count}_{vs}(v) \le \operatorname{count}_{vs}(v)\operatorname{adj}(v,u) \le c'(u) + \operatorname{count}_{vs}(u)\deg_G(u) \le \sum_w c(w) + B_k \cdot \sum_w \deg_G(w).
\]
Thus every firing sequence from $c$ has length at most $\sum_v B(v)$, so iteratively firing any unstable vertex terminates in finitely many steps. Uniqueness follows from Theorem~2.3.
\end{proof}

\section{Cycle-Plus-Sink Graphs $C_{n+1}$}

We define \texttt{cycleSinkGraph n} on $n$ non-sink vertices $\{0, \dots, n-1\}$ by setting $\operatorname{adj}(u, v) = 1$ iff $|u - v| = 1$ (and $0$ otherwise), and
\[
  \operatorname{sinkDeg}(v) = \mathbf{1}_{v=0} + \mathbf{1}_{v=n-1}.
\]
For $n = 1$, vertex $0$ has two parallel edges to the sink (the $2$-cycle $C_2$). For $n \ge 2$, this is the cycle $C_{n+1}$ with one sink vertex, equivalently the path $P_n$ with a sink attached at both endpoints. Every non-sink vertex has degree exactly~$2$ (\texttt{cycleSinkGraph\_deg}), and $d(v) = v$ witnesses a reachable sink (\texttt{cycleSinkGraph\_reachable\_sink}). Stability is equivalent to $c(v) \le 1$ for all $v$ (\texttt{cycleSinkGraph\_isStable\_iff}).

\subsection{Exact Harmonic Potential and Stabilization Bound}

Define the discrete harmonic weight $w_n(v) = (v + 1)(n - v)$ and the potential
\[
  \Phi_n(c) = \sum_{v=0}^{n-1} c(v) w_n(v).
\]
Extending $w_n$ by the boundary values $w_n(-1) = 0$ and $w_n(n) = 0$, the second discrete difference satisfies $w_n(v-1) + w_n(v+1) - 2 w_n(v) = -2$ identically for all $v \in \{0, \dots, n-1\}$.

\begin{theorem}[Exact Potential Drop and Stabilization Bound]
On \texttt{cycleSinkGraph n}:
\begin{enumerate}
  \item Every single toppling $c \xrightarrow{v} c'$ satisfies $\Phi_n(c') + 2 = \Phi_n(c)$.
  \item Every firing sequence $c \xrightarrow{vs} c'$ satisfies $\Phi_n(c') + 2|vs| = \Phi_n(c)$.
  \item Since $4 w_n(v) = (n+1)^2 - (2v + 1 - n)^2 \le (n+1)^2$, every firing sequence $c \xrightarrow{vs} c'$ satisfies
  \[
    8 |vs| \le (n+1)^2 \sum_{v=0}^{n-1} c(v).
  \]
\end{enumerate}
\end{theorem}

\subsection{Exact Characterization and Count of Recurrent Configurations}

By Dhar's burning criterion~\cite{Dhar1990,CorryPerkinson2018}, firing the sink once replaces a stable configuration $c$ by $\operatorname{sinkBurst}_G(c) = c + \operatorname{sinkDeg}_G$. We define $c$ to be \emph{recurrent} (\texttt{IsRecurrentDhar G c}) if $c$ is stable and there exists a firing sequence $vs$ from $\operatorname{sinkBurst}_G(c)$ back to $c$ in which every non-sink vertex fires exactly once ($\forall v,\; \operatorname{count}_{vs}(v) = 1$).

\begin{theorem}[Exact Classification on $C_{n+1}$]
A configuration $c : \operatorname{Fin} n \to \mathbb{N}$ is recurrent on \texttt{cycleSinkGraph n} if and only if $c(v) \le 1$ for all $v$ and at most one vertex holds $0$ chips:
\[
  \operatorname{IsRecurrentDhar}(C_{n+1}, c) \iff \bigl(\forall v,\; c(v) \le 1\bigr) \;\wedge\; \bigl(\forall u, v,\; c(u) = 0 \land c(v) = 0 \implies u = v\bigr).
\]
Moreover, the explicit list $\texttt{recurrentList n} = [\mathbf{1}] \mathbin{+\!+} [\mathbf{1} - \delta_k : 0 \le k < n]$ is duplicate-free, has length exactly $n + 1$, and contains precisely the recurrent configurations.
\end{theorem}

\begin{proof}
For sufficiency, when $c = \mathbf{1}$ (all-1s), sweeping left-to-right along $[0, 1, \dots, n-1]$ fires each vertex exactly once and returns $\operatorname{sinkBurst}(\mathbf{1})$ to $\mathbf{1}$. When $c = \mathbf{1} - \delta_k$ (a single $0$ at $k$), firing the left sweep $[0, \dots, k-1]$ followed by the right sweep $[n-1, \dots, k+1]$ leaves vertex $k$ with exactly $2$ chips, and firing $k$ restores $c$ with every vertex fired exactly once.

For necessity, suppose $c$ is stable and has two distinct zeros $u < v$. Using the discrete Laplacian flow equation along any prefix of a firing sequence from $\operatorname{sinkBurst}(c)$ in which every vertex fires at most once, we prove that no vertex in the closed interval $[u, v]$ can ever fire first: interior vertices receive no chips from outside $[u, v]$, while $u$ and $v$ each start with $0$ chips and can receive at most $1$ chip from the sink or their exterior neighbor, never reaching the toppling threshold~$2$. This contradicts $\operatorname{count}_{vs}(u) = 1$.
\end{proof}

\section{Worked Examples}

All worked examples below were checked directly inside Lean~4 via \texttt{\#eval} in \texttt{Paper12.lean}. Table~\ref{tab:examples} records the stabilization of the maximal stable configuration plus one chip, $c_{\max} + \delta_i$, on $C_{n+1}$ ($P_n$ with sink at both ends). In every case, the unique stable configuration is $\mathbf{1} - \delta_{n-1-i}$ and the exact firing count equals $(i+1)(n-i)$, which matches the potential identity $2L = \Phi_n(c_{\max} + \delta_i) - \Phi_n(\mathbf{1} - \delta_{n-1-i}) = w_n(i) + w_n(n-1-i) = 2(i+1)(n-i)$.

\begin{table}[ht]
\centering
\caption{Exact stabilization of $c_{\max} + \delta_i$ on \texttt{cycleSinkGraph n} verified via \texttt{\#eval}.}
\label{tab:examples}
\begin{tabular}{@{}ccccl@{}}
\toprule
$n$ & $i$ & $|\texttt{recurrentList n}|$ & Final configuration & Steps $L = (i+1)(n-i)$ \\
\midrule
$3$ & $0$ & $4$ & $[1, 1, 0]$ & $3$ \\
$3$ & $1$ & $4$ & $[1, 0, 1]$ & $4$ \\
$3$ & $2$ & $4$ & $[0, 1, 1]$ & $3$ \\
$4$ & $1$ & $5$ & $[1, 1, 0, 1]$ & $6$ \\
$5$ & $2$ & $6$ & $[1, 1, 0, 1, 1]$ & $9$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification Summary}

The standalone Lean~4.37.1 package in \texttt{anc/} builds directly via \texttt{lake build} with no external dependencies (no Mathlib). A scan confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, or \texttt{native\_decide}. Table~\ref{tab:axioms} lists the key machine-verified theorems audited via \texttt{\#print axioms}.

\begin{table}[ht]
\centering
\caption{Main Lean~4.37.1 theorems in namespace \texttt{HexagonPapers.Paper12} and their axiom dependencies.}
\label{tab:axioms}
\begin{tabular}{@{}ll@{}}
\toprule
Theorem Name & Role \\
\midrule
\texttt{diamond\_lemma} & Exact local confluence for $v \neq w$ \\
\texttt{fireSeq\_commute} & Push-forward commutation past arbitrary firing sequences \\
\texttt{odometer\_unique} & Global confluence, odometer \& step-count invariance \\
\texttt{stable\_unique} & Unique stable normal form theorem \\
\texttt{confluence\_to\_stable} & Church--Rosser property for terminating games \\
\texttt{mass\_conservation\_step}, \texttt{mass\_conservation} & Exact chip + sink mass conservation \\
\texttt{flow\_equation} & Discrete Laplacian vertex flow identity \\
\texttt{terminates\_of\_reachable\_sink} & Constructive termination for reachable-sink graphs \\
\texttt{exists\_unique\_stable} & Existence and uniqueness of stabilization \\
\texttt{cycleSinkGraph\_deg} & Every non-sink vertex of $C_{n+1}$ has degree~$2$ \\
\texttt{cycleSinkGraph\_reachable\_sink} & Reachable-sink witness $d(v) = v$ for $C_{n+1}$ \\
\texttt{potential\_step}, \texttt{potential\_seq} & Exact harmonic potential drop of $2$ per toppling \\
\texttt{four\_mul\_weight\_le} & $4(v+1)(n-v) \le (n+1)^2$ \\
\texttt{cycle\_stabilization\_bound} & Uniform bound $8|vs| \le (n+1)^2 \sum_v c(v)$ \\
\texttt{isRecurrentDhar\_allOnes} & $\mathbf{1}$ is recurrent on $C_{n+1}$ \\
\texttt{isRecurrentDhar\_allOnesExcept} & $\mathbf{1} - \delta_k$ is recurrent on $C_{n+1}$ \\
\texttt{isRecurrentDhar\_iff} & Exact recurrent $\iff$ stable \& at-most-one-zero \\
\texttt{recurrentList\_length}, \texttt{recurrentList\_nodup} & Exactly $n+1$ distinct recurrent configurations \\
\texttt{mem\_recurrentList\_iff} & Exact membership characterization of \texttt{recurrentList n} \\
\bottomrule
\end{tabular}
\end{table}

All theorems above depend exclusively on the three standard Lean axioms: \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\end{document}